\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[margin=1.14in]{geometry}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{26,65,105}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={Fourier-Mukai support dimension and reconstruction after blowup},
 pdfauthor={},pdfsubject={Algebraic geometry},pdfcreator={pdfLaTeX}]{hyperref}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\PP}{\mathbb P}
\newcommand{\D}{\mathrm D}
\newcommand{\OO}{\mathcal O}
\newcommand{\iso}{\simeq}
\newcommand{\ssupp}{\operatorname{Supp}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\bl}{\operatorname{Bl}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\Auteq}{\operatorname{Auteq}}

\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\PGL}{\operatorname{PGL}}
\newcommand{\eps}{\varepsilon}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{theorem}{section}
\begin{document}
\begin{center}
{\LARGE\bfseries Fourier--Mukai support dimension\\[4pt]
and reconstruction after blowup\par}
\end{center}
\begin{abstract}
We prove both assertions of Uehara's Conjecture 5.5. The maximum
dimension of a source-dominating component of an autoequivalence kernel
is a derived invariant. In fact the same maximum is attained among
equivalences to any fixed partner. The proof uses composition with
an intervening ample twist to realize ordinary composition of closed
support relations. We also answer Uehara's Problem 4.5 by constructing
a full-support autoequivalence for every variety with numerically
trivial canonical bundle via equivariant descent from a finite \'etale cover.

We also give a criterion forcing every derived equivalence out of a
variety to be of \(K\)-equivalent type. One consequence applies to the
blowup of any smooth projective variety with semiample canonical bundle
at a point. For specified blowups of products of K3 surfaces over a
canonically polarized base or a point, we prove that every smooth
projective derived or \(K\)-equivalent partner is isomorphic to the
original variety. We use this result and the K3 construction of Hexagon
2612.04003v1 to obtain universal computably enumerable derived and
\(K\)-equivalence relations in a single family for each nonnegative
Kodaira dimension. The autoequivalence group of a fixed example
also has a universal orbit relation on categories with prescribed support.
\end{abstract}

\section{Questions and results}

Throughout the geometric arguments a variety is integral, smooth and
projective over \(\C\), unless explicitly stated otherwise. Put
\(\D(X)=D^b(\operatorname{Coh} X)\), with exact \(\C\)-linear
equivalences. By Orlov's theorem \cite{Orl}, an equivalence
\(\Phi:\D(X)\to\D(Y)\) has a Fourier--Mukai kernel \(P\) on
\(X\times Y\), unique up to isomorphism. Put
\[
 R_\Phi=\ssupp P,\qquad
 d(\Phi)=\max\{\dim C:C\text{ an irreducible component of }R_\Phi
                   \text{ dominating }X\}.
\]
The support here and throughout is the union of the supports of the
cohomology sheaves, with its reduced structure. Following
\cite[Section~2.1]{Tri}, a Fourier--Mukai \emph{transform} here
is an integral functor which is an equivalence. We also work with
kernels that need not induce equivalences in Lemma~\ref{l:ample}. The requirement
on the first projection is essential. There may be other components
over special points of \(X\).

Uehara \cite[Sections~4--5]{Tri} defines the Fourier--Mukai support
dimension of \(X\) by
\[
 N_X=\max_{\Phi\in\Auteq\D(X)} d(\Phi).
\]
A variety of dimension \(n\) is of \emph{\(K\)-equivalent type}
if \(N_X=n\). An equivalence out of \(X\) is of \(K\)-equivalent
type if its support has a component of dimension \(n\) dominating
\(X\). Two varieties are \emph{Fourier--Mukai partners} if their
derived categories are equivalent. Their dimensions agree, for instance
by compatibility with the Serre functors applied to a skyscraper sheaf.
Write \(N_{X,Y}\) for the maximum of \(d(\Phi)\) over all equivalences
from \(X\) to a fixed partner \(Y\).

\begin{theorem}[Support dimension]\label{t:ue}
For any Fourier--Mukai partners \(X,Y\) one has
\[
 N_{X,Y}=N_X=N_Y=N_{Y,X}.
\]
If \(X\) is of \(K\)-equivalent type then every equivalence from
\(X\) to any smooth projective partner is of \(K\)-equivalent type.
In particular both parts of \cite[Conjecture~5.5]{Tri} hold.
\end{theorem}

We also answer \cite[Problem~4.5]{Tri} in
Theorem~\ref{t:cy}: \(N_X=2n\) precisely when \(K_X\equiv0\).
The proof handles permutations of the irreducible factors of a
Beauville--Bogomolov cover and the scalar ambiguity in linearizing
their projective twist kernels.

The argument for Theorem~\ref{t:ue} does not identify the supports of an equivalence and
its conjugate. Even the identity equivalence can be a composite of two
equivalences with full support. Instead we use an ample line bundle
on the intermediate variety. For every sufficiently high power, the
support of the resulting convolution is exactly the relational
composite of the two supports. This leads to an inequality for the
dimension of an arbitrary image of a component, including when its
second projection is far from dominant.

\paragraph{From support to the variety.}
We use \(K\)-equivalence in the sense of equality of the pullbacks of
canonical divisors to a common smooth projective birational model,
using compatible rational volume forms. A birational map with this
property is called crepant. An isomorphism provides a crepant map.
Kawamata's comparison \cite{Kaw} asks in particular whether
\(K\)-equivalence implies derived equivalence. Its converse even for
birational varieties admits counterexamples by Uehara \cite{Ueh}.
The strict inequality question for fully faithful embeddings has its
own counterexamples \cite{ZZ}. The results below concern equality.

\begin{theorem}[Point blowup]\label{t:point}
Let \(V\) have dimension at least two and semiample canonical bundle.
If \(X\) is its blowup at a point, then \(X\) is of
\(K\)-equivalent type. Every Fourier--Mukai partner of \(X\)
is \(K\)-equivalent to \(X\).
\end{theorem}

The positive-dimensional centers in our main geometric result need
a more precise condition. Write \(M=\prod_{i=1}^r S_i\) with \(r\geq1\)
and \(S_i\) projective K3 surfaces. Let \(B\) be a point or a smooth
projective variety with ample canonical bundle. Put \(V=M\times B\).
Consider a blowup of \(V\) in a disjoint union of smooth connected
centers \(Z_j\) of codimension at least two, each contained in a
single fibre over \(B\). Several centers may lie in the same fibre.
Call such centers \emph{vertical}. Use \(\pi_i\) for the projection
to \(S_i\). We impose one of the following alternatives for each \(i\).
\begin{enumerate}
\item Some \(Z_j\) projects to a point of \(S_i\).
\item Two centers project into disjoint smooth irreducible curves of
negative self-intersection on \(S_i\), one center into each curve.
\item Some \(Z_j\) projects into a smooth irreducible curve \(C\) of
negative self-intersection on \(S_i\), and for some \(b\in B\) the
whole slice \(\pi_i^{-1}C\cap(M\times\{b\})\) is contained in the
union of the centers, while the full fibre \(M\times\{b\}\) is not.
\end{enumerate}
In each alternative other projections of the centers may be arbitrary.

\begin{theorem}[Absolute reconstruction]\label{t:recovery}
Let \(X\) be a blowup in disjoint vertical centers as above.
\begin{enumerate}
\item Without any restriction on their projections, every crepant
birational map from \(X\) to a smooth projective variety is an
isomorphism.
\item Under the stated projection conditions every equivalence
\(\D(Y)\to\D(X)\), for any smooth projective \(Y\), is of
\(K\)-equivalent type. The unique support component dominating \(Y\)
is the graph of an isomorphism \(Y\to X\).
\end{enumerate}
Consequently the only smooth projective Fourier--Mukai partner
and the only smooth projective \(K\)-equivalent partner of such an
\(X\), up to isomorphism, are \(X\) itself.
\end{theorem}

The second assertion quantifies over arbitrary smooth projective
partners. It does not assume a blowup presentation on the other side.
The proof uses canonical sections as in Toda \cite{Tod}. Only
set-theoretic support is needed, even over the singular fibres.
It does not require a relative equivalence over the canonical model.
For results on actual relative complexes see Lieblich and Olsson
\cite{LO}. Li's graph criterion for derived embeddings \cite{Li}
uses bigness of one of the relevant canonical or anticanonical
bundles. In Theorem~\ref{t:recovery} neither positivity hypothesis
holds. Hu and Krah \cite{HK} obtain strong reconstruction and
autoequivalence statements for certain surface blowups, including
point blowups of minimal surfaces of nonnegative Kodaira dimension
without \((-2)\)-curves. In our setting \((-2)\)-curves can supply
the projection conditions.

\paragraph{An application to decision problems.}
An equivalence relation is computably enumerable if its related pairs
can be enumerated. Such a relation is \emph{universal} if every
computably enumerable equivalence relation \(E\) on the natural numbers
admits a total computable reduction \(m\mapsto p_m\), meaning that
\(m\,E\,n\) exactly when \(p_m\) and \(p_n\) are related.

\begin{theorem}[A universal family]\label{t:univ}
For each integer \(h\geq0\) there is a smooth projective family
\(\mathcal X\to\PP^1_{\Q}\) with geometrically integral fibres of
Kodaira dimension \(h\). On rational parameters the following relations
coincide:
\begin{enumerate}
\item isomorphism of fibres over \(\Q\),
\item complex derived equivalence of fibres,
\item complex \(K\)-equivalence of fibres.
\end{enumerate}
The common relation is universal computably enumerable. The class of
\(1\) is complete among computably enumerable sets under many-one
reductions. The same comparisons hold over every characteristic-zero
field, using linear equivalences over that field.

The complex fibres are mutually birational and diffeomorphic. Each
has no other smooth projective partner of either kind up to
isomorphism. They admit semiorthogonal decompositions with termwise
equivalent components in the same order. For \(h=0\) and \(h\geq 2\)
they can be taken simply connected.
\end{theorem}

The undecidability input is the specific simultaneous automorphism
system of \cite{Iso}. Ordinary isomorphism for every Kodaira dimension
already appears there. The main modification is that a real
determinant sign, propagated through that system, removes the need
for an additional blowup enforcing preservation of a two-form.
This places the examples within Theorem~\ref{t:recovery}(1).
Liang \cite{Liang} studies related problems for derived Morita
equivalence of commutative DG algebras and isomorphism of affine
hypersurfaces. Here the inputs are classical smooth projective
varieties. Section~\ref{s:orbits} also gives a version in one
fixed derived category.

\section{Convolution with an ample twist}

For closed relations \(R\subset X\times Y\) and \(S\subset Y\times Z\)
write \(S\circ R\) for the image of \(R\times_Y S\) in \(X\times Z\).
This is closed by properness. Write \(R^t\) for the reversed relation.
For a point \(x\) write \(R_x\) for the fibre in \(Y\).

\begin{lemma}[Realizing the composite]\label{l:ample}
Let \(P\in\D(X\times Y)\) and \(Q\in\D(Y\times Z)\) be any kernels,
and let \(L\) be ample on \(Y\). Write \(p_{ij},p_i\) for the projections
from \(X\times Y\times Z\). For all sufficiently large integers \(m\)
the kernel
\[
 K_m=Rp_{13*}\bigl(Lp_{12}^*P\otimes^{\mathbf L}Lp_{23}^*Q
                         \otimes p_2^*L^m\bigr)
\]
has support \((\ssupp Q)\circ(\ssupp P)\). If both kernels induce
equivalences then every \(K_m\) does.
\end{lemma}
\begin{proof}
Write \(F\) for the derived tensor product of the first two factors.
At a point of the triple product its derived residue fibre is the
tensor product over the residue field of the two derived fibres,
after field extension. A tensor product of two nonzero bounded
complexes of vector spaces is nonzero. Perfectness and derived
Nakayama therefore give
\[
 \ssupp F=p_{12}^{-1}(\ssupp P)\cap p_{23}^{-1}(\ssupp Q).
\]
The line bundle \(A=p_2^*L\) is relatively ample for \(p=p_{13}\).
For every cohomology sheaf \(G\) of \(F\), relative Serre vanishing
and relative generation give, for all large \(m\),
\[
 R^i p_*(G\otimes A^m)=0\ (i>0),\qquad
 p^*p_*(G\otimes A^m)\twoheadrightarrow G\otimes A^m .
\]
One bound suffices for the finitely many \(G\). Relative generation
implies that the support of \(p_*(G\otimes A^m)\) contains
\(p(\ssupp G)\), and properness gives the converse inclusion.
The direct-image spectral sequence has just the column of ordinary
pushforwards. Taking the union of the resulting supports gives exactly
\(p(\ssupp F)\). Finally \(K_m\) represents the composite of the first
transform, tensoring by \(L^m\), and the second transform, which proves
the assertion about equivalences.
\end{proof}

The integer in Lemma~\ref{l:ample} may depend on the two kernels.
For a finite string of equivalences we can insert twists successively,
choosing a new power after each composition. No uniform bound on the
powers, or on the equivalence kernels, is required.

\begin{lemma}\label{l:relation}
If \(R=R_\Phi\) for an equivalence \(\D(X)\to\D(Y)\), both projections
of \(R\) are surjective. The inverse equivalence has support \(R^t\).
For each closed point \(x\), \(R_x=\ssupp\Phi(\OO_x)\) is connected.
\end{lemma}
\begin{proof}
The transform of the skyscraper is the derived restriction of the
kernel to \(\{x\}\times Y\). Derived Nakayama identifies its support
with \(R_x\), and an equivalence cannot kill this object. The adjoint
kernel is the transposed derived dual up to a line bundle and a shift.
Duality of perfect complexes preserves support, giving the assertions
about the inverse and the second projection. A bounded complex whose
cohomology is supported on two disjoint closed sets splits into the
two parts, by decomposing its cohomology sheaves and using vanishing of
all Ext groups between disjoint supports in the truncation triangles.
The endomorphism ring of the transform is \(\C\), proving connectedness.
\end{proof}

\section{Proof of the support-dimension conjecture}

Let \(n=\dim X=\dim Y\). For any equivalence \(\Phi\) define
\(r(\Phi)=d(\Phi)-n\). This is the dimension of a general fibre of the
whole relation \(R_\Phi\) over \(X\), by discarding the components
whose projections lie in proper closed sets. For every \(x\) one has
\begin{equation}\label{eq:lower}
 \dim (R_\Phi)_x\geq r(\Phi).
\end{equation}
Indeed a component attaining the maximum surjects onto the source by
properness, and its fibre dimension can only jump up.

\begin{proposition}[A bound for the other projection]\label{p:bound}
Let \(C\) be any component of \(R_\Phi\) dominating \(X\). Then
\[
 \dim C-\dim \operatorname{pr}_Y(C)\ \leq\ N_X-n.
\]
In particular \(d(\Phi)\leq N_X\). If \(\dim C=N_X\), the component
dominates both factors.
\end{proposition}
\begin{proof}
Let \(T=\operatorname{pr}_Y(C)\). For every closed \(x\) choose
\(y\) with \((x,y)\in C\). Then
\[
 (R_\Phi^t\circ R_\Phi)_x\supseteq
 \{x'\in X:(x',y)\in C\}.
\]
The set on the right has dimension at least \(\dim C-\dim T\),
by the fibre dimension theorem applied to \(C\to T\).
By Lemma~\ref{l:ample} with the kernel of the inverse in second
position, the left side is the fibre of the support of an
autoequivalence of \(X\). Taking a general \(x\) proves the bound.
Since \(\dim T\leq n\), the remaining claims follow.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:ue}]
Proposition~\ref{p:bound} gives \(N_{X,Y}\leq N_X\).
Choose an autoequivalence of \(Y\) attaining \(N_Y\), with support
\(S\), and any equivalence from \(X\) to \(Y\), with support \(R\).
The maximum exists because the dimensions are integers between \(n\)
and \(2n\), and the identity is available. For every closed \(x\in X\)
choose any \(y\in R_x\). Then
\[
 (S\circ R)_x\supseteq S_y,\qquad
 \dim S_y\geq N_Y-n
\]
by \eqref{eq:lower}. In particular there is no requirement that the
chosen \(y\) be a general point of \(Y\). Lemma~\ref{l:ample} realizes
\(S\circ R\) as the support of an equivalence from \(X\) to \(Y\).
Consequently
\[
 N_Y\leq N_{X,Y}\leq N_X.
\]
Interchanging \(X,Y\) proves the equalities. If \(N_X=n\), every
source-dominating component of every such equivalence has dimension
\(n\), and at least one exists. This is the second assertion.
\end{proof}

\begin{remark}
The untwisted composite with the inverse usually cannot replace
Lemma~\ref{l:ample}. For example, the Poincar\'e transform of a
positive-dimensional abelian variety to its dual has full support
\cite{Mukai}, as does its inverse. Their ordinary composite has
diagonal support. The twisted composite for high powers has full
support. Thus equality of relations without the ample twist would
already fail in the simplest full-support example. Uehara's proof of
\cite[Proposition~4.6]{Tri} already uses an intervening ample
line bundle for this abelian example, proving full support by the
cohomological transform. Lemma~\ref{l:ample} works at the level of
closed supports for arbitrary kernels.
\end{remark}

\begin{corollary}\label{c:all}
For a fixed \(X\) and any partner \(Y\), a single equivalence
\(X\to Y\) with \(d(\Phi)=N_X\) realizes the largest possible
source support dimension. Every component attaining that dimension
dominates both sides. If \(N_X=2n\) there is a full-support equivalence
to every partner.
\end{corollary}
\begin{proof}
Use the equality with \(N_{X,Y}\) and Proposition~\ref{p:bound}.
A closed irreducible subset of dimension \(2n\) in \(X\times Y\)
is the whole product.
\end{proof}

\section{When support dimension is minimal}\label{s:min}

For use in reconstruction we give the details connecting the
dimension condition to ordinary birational geometry. These follow
the familiar kernel and determinant arguments of Kawamata and
Uehara \cite{Kaw,Tri}. A point of the target and its skyscraper are
distinguished by writing \(\OO_x\) for the latter.

\begin{lemma}\label{l:graph}
Let \(\Phi:\D(Y)\to\D(X)\) be an equivalence. Suppose that over a
general \(y\) the fibre \((R_\Phi)_y\) is finite. Then the unique
component of \(R_\Phi\) dominating \(Y\) is the closure of the graph
of a crepant birational map \(g_\Phi:Y\dashrightarrow X\).
For general \(y\) the object \(\Phi(\OO_y)\) is a shift of
\(\OO_{g_\Phi(y)}\).
\end{lemma}
\begin{proof}
By Lemma~\ref{l:relation}, the general fibre consists of a single
point. On a dense open each dominating component of the reduced
support is finite \'etale, by characteristic zero. The distinct
components can be made disjoint there by discarding the images of
their intersections. Thus there is a unique dominating component
and its degree over \(Y\) is one.

For a complex with cohomology supported at one point, a nonzero
highest cohomology module admits a surjection onto the residue field,
and the latter injects into a nonzero lowest cohomology module via
its socle. If their degrees are \(a>b\), the composite together
with the two truncation maps gives a morphism into the shift by
\(b-a<0\), nonzero on the indicated cohomology. Negative self Hom
groups vanish for the image of a skyscraper under an equivalence.
Thus there is just one cohomology module. It has length one since
otherwise the same composite through the residue field would give
a nonzero nonscalar endomorphism. Distinct general points cannot map
to shifts of the same skyscraper since they are orthogonal in all
degrees. This proves generic injectivity of the induced rational map,
hence birationality by dimension and separability.

Write \(P\) for the kernel. With \(p_Y,p_X\) the two projections from
\(Y\times X\), the adjoint formulas and uniqueness of the inverse
kernel give
\begin{equation}\label{eq:serre}
 P\otimes p_Y^*\omega_Y\iso P\otimes p_X^*\omega_X .
\end{equation}
Resolve the graph component with maps \(q:W\to Y\) and \(p:W\to X\).
Choose a cohomology sheaf of \(P\) nonzero at its generic point.
Pull it back as an ordinary sheaf to \(W\), then divide by torsion.
The resulting sheaf has positive rank \(k\) by Nakayama. The
isomorphism \eqref{eq:serre} gives the same sheaf on the two sides
with the respective canonical twists. Taking determinants, with double
duals, yields \(p^*\omega_X^k\iso q^*\omega_Y^k\).

For completeness, this already implies equality for compatible
canonical divisors. Write \(D_p=K_{W/X}\) and \(D_q=K_{W/Y}\).
Both are effective and supported on the corresponding exceptional
primes, with positive coefficients there, by the determinant of the
differential of a birational morphism between smooth varieties.
The preceding calculation gives \(kD_p\sim kD_q\).
But the complete system of \(kD_p\) consists of one divisor. A rational
function with poles only on \(p\)-exceptional divisors is regular on
\(X\) off a subset of codimension at least two, hence regular and
constant. Thus \(D_p=D_q\) and the canonical pullbacks agree.
\end{proof}

\begin{remark}
The proof only asserts a shift of a skyscraper on a dense open.
A kernel can have extra components on the complement. If the
birational map in Lemma~\ref{l:graph} is regular everywhere, its
whole graph lies in the closed support, so for \emph{every} closed
point the support of the transform contains the indicated image.
The distinction matters for the orbit problem below.
\end{remark}

\subsection*{Fixed divisors as tests on the full support}

Write \(\operatorname{Bs}_m(X)\) for the base locus of
\(\lvert mK_X\rvert\). For each \(m>0\), conjugation by an
equivalence identifies pluricanonical section spaces, compatibly with
multiplication \cite[Section~4]{Tod}. More explicitly, a section of
\(\omega_Y^m\) is a morphism of kernels
\(\OO_{\Delta_Y}\to\Delta_{Y*}\omega_Y^m\).
Conjugating by \(P\) and its inverse takes it to the corresponding
diagonal morphism on \(X\), using the iterates of
\eqref{eq:serre}. Composing back with \(P\) identifies the two
multiplication maps on \(P\) under the isomorphism of canonical
twists. The construction is at the level of kernels, so it can be
restricted to a derived residue fibre.

\begin{lemma}\label{l:membership}
For every \((y,x)\in R_\Phi\) one has
\[
 y\in\operatorname{Bs}_m(Y)
 \quad\Longleftrightarrow\quad
 x\in\operatorname{Bs}_m(X).
\]
For a fixed \(y\) outside this locus all points of \((R_\Phi)_y\)
have the same image under the \(m\)-canonical map of \(X\).
\end{lemma}
\begin{proof}
The derived residue fibre of \(P\) at the pair is nonzero. A
multiplication map on it vanishes exactly when the scalar given by
the section vanishes. Hence the two systems have matching subspaces
of sections vanishing at the two points. These are either the full
spaces or the hyperplanes defining the projective images.
\end{proof}

Suppose \(\beta:X\to V\) is obtained by blowing up disjoint smooth
connected centers of codimension at least two in a variety with
semiample canonical bundle. One may further blow up smooth connected
centers of codimension at least two above the initial centers.
For any \(m>0\) such that \(\lvert mK_V\rvert\) is free,
\begin{equation}\label{eq:fixed}
 \lvert mK_X\rvert=mK_{X/V}+\beta^*\lvert mK_V\rvert.
\end{equation}
Pullbacks have the indicated fixed divisor and every section descends
off the original centers and then extends over them by normality.
All exceptional primes have positive coefficients. The support of the
fixed divisor is exactly the inverse image of the original centers.
Its connected components are the inverse images of the individual
centers since \(\beta\) is proper with connected fibres.

\begin{corollary}\label{c:test}
For an equivalence to such an \(X\), given any original center \(Z\)
there is a closed point \(y\) on the source such that
\[
 \beta\bigl((R_\Phi)_y\bigr)\subseteq Z .
\]
If \(x\) is outside the exceptional locus, there is a closed point
\(y\) whose support fibre contains \(x\), misses every exceptional
divisor, and is contained in the same pluricanonical fibre as \(x\).
\end{corollary}
\begin{proof}
In the first case choose \(x\) over \(Z\) and in either case choose
\(y\) over \(x\) using the second projection of the support.
Lemma~\ref{l:membership} puts the entire support fibre in the base
locus in the first case and outside it in the second. In the first
case its connectedness prevents it from meeting two components.
The assertion on the moving system follows from the same lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:point}]
Take any equivalence \(\D(Y)\to\D(X)\). Map the support to
\(Y\times V\) by \(\id\times\beta\). Its image is closed and by
Corollary~\ref{c:test} has a fibre consisting of one point. Upper
semicontinuity for a proper map gives finite general fibres. For
general \(y\) the full support avoids the exceptional divisor by
Lemma~\ref{l:membership} and existence of a nonzero pluricanonical
section. The original support therefore also has finite general
fibres. Apply Lemma~\ref{l:graph}. This includes every autoequivalence
of \(X\), giving \(N_X=\dim X\).
\end{proof}

The same proof works in the presence of any further disjoint centers
or modifications above them, provided one original connected center
is a point. The argument also works when the canonical ring has only
a point as its projective spectrum. In particular the centre can be
detected entirely by the fixed part of the canonical system.

\section{Projection to a negative curve}\label{s:negative}

A positive-dimensional center need not yield a zero-dimensional
projected support fibre on the ambient variety. Instead we make a
separate specialization on each surface. The source points used in
these specializations can differ.

\begin{lemma}\label{l:negative}
Let \(H\) be a smooth irreducible projective variety, \(S\) a smooth
projective surface, and \(C\subset S\) a smooth irreducible curve
with \(C^2<0\). Let \(T\subset H\times S\) be an irreducible closed
subvariety dominating \(H\). Suppose \(T_h\subseteq C\) for some
closed point \(h\). Then either \(T\to H\) has finite general fibres
or \(T=H\times C\).
\end{lemma}
\begin{proof}
The result for a point \(H\) is immediate. A general fibre cannot
have dimension two by upper semicontinuity at \(h\). Suppose the
general dimension is one and \(T\ne H\times C\). Then
\(T\cap(H\times C)\) has dimension at most \(\dim H\). Consequently
over a nonempty open in \(H\) the fibres are one-dimensional and
have no curve component in \(C\). Their one-cycles have nonnegative
degree against \(C\).

Take an integral curve in \(H\) passing through \(h\) and meeting
this open, by successive general sufficiently ample sections through
\(h\) if \(\dim H>1\). Work over the discrete valuation ring of the
normalization at a branch above \(h\). In the constant surface over
the ring take the schematic closure of the generic fibre of the
pulled-back correspondence. This closure is contained in the
pullback of \(T\) and is flat by torsion freeness. Constancy of the
Hilbert polynomial gives a nonzero special one-cycle, supported in
\(C\), hence equal to \(a[C]\) for some \(a>0\). The degree of
\(\OO_S(C)\) on the fibres is constant in a flat projective family
of curves. Indeed it is the difference of the Euler characteristics
with and without that twist, equal to the degree on the fundamental
cycle by additivity and the curve Riemann--Roch formula. Terms with
zero-dimensional support cancel. The special degree \(aC^2<0\)
contradicts the nonnegative generic degree.
\end{proof}

\begin{proposition}\label{p:proj}
Suppose \(X\) is as in Theorem~\ref{t:recovery} with the projection
conditions. One may also make further smooth blowups in codimension
at least two above the specified centers. For any equivalence
\(\Phi:\D(Y)\to\D(X)\) the support has finite general fibres over \(Y\).
\end{proposition}
\begin{proof}
Here \(K_V\) is pulled back from \(K_B\) since the surface factors
have trivial canonical bundles. If \(B\) has positive dimension, take
\(m\) such that \(mK_B\) is very ample. Otherwise take \(m=1\).
By Lemma~\ref{l:membership} over general \(y\) the support avoids the
exceptional locus and its image on \(V\) lies over a single point of
\(B\).

Take any component \(D\) of \(R_\Phi\) dominating \(Y\).
Its image \(T_i\subset Y\times S_i\) under \(\id\times(\pi_i\beta)\)
is a closed irreducible correspondence, surjective over \(Y\).
In particular it has a nonempty fibre at every test point supplied by
Corollary~\ref{c:test}. In the first alternative for \(S_i\) one
such fibre is a point. In the second alternative one fibre is contained
in the first negative curve and another is contained in the second.
Lemma~\ref{l:negative} and disjointness exclude a positive-dimensional
general fibre.

In the third alternative, a fibre of \(T_i\) lies in \(C\). Over
the specified \(b\), take a point of the ambient fibre outside all
centers and lift it to \(X\). By Corollary~\ref{c:test} a source
point over it has entire support disjoint from the exceptional locus
and mapping to \(M\times\{b\}\). Its \(i\)-th projection misses \(C\),
since the entire slice over \(C\) at \(b\) has been blown up.
Again \(T_i\ne Y\times C\), and the lemma applies.

The finitely many coordinate projections thus have finite fibres on
a common dense open. The image in \(V\) of the fibre of \(D\) there
is finite. Since the blowdown is an isomorphism away from the
exceptional locus, the fibre itself is finite. Finally the components
not dominating \(Y\) miss a common dense open by properness.
\end{proof}

\begin{remark}
Two issues are worth isolating. First, the chosen component need not
dominate the target. Testing the entire connected support fibre and
then using surjectivity of the chosen component onto the source
avoids this assumption. Second, when \(B\) is a point there need be
no moving pluricanonical system at all. Two incompatible negative
marks on each relevant surface suffice.
\end{remark}

\section{Crepant maps and disjoint exceptional divisors}\label{s:crepant}

We now prove the rigidity assertion without any support or projection
hypothesis. This is the step which excludes smooth projective partners
that might have an entirely different geometric presentation.

\begin{lemma}\label{l:negativity}
Let \(q:W\to Y\) be a projective birational morphism between smooth
projective varieties. A \(q\)-exceptional effective divisor \(F\)
having nonnegative intersection with every \(q\)-contracted curve
is zero.
\end{lemma}
\begin{proof}
Take a general very ample divisor \(A\) on \(W\), avoiding all
exceptional prime components, and put \(G=q^*q_*A-A\). The divisor
\(q_*A\) is Cartier by smoothness. Every exceptional prime has
positive coefficient in \(G\): over the general point of its image the
positive-dimensional fibre meets \(A\), so the image lies in
\(\ssupp q_*A\). Furthermore \(G\cdot\Gamma<0\) for every
\(q\)-contracted curve \(\Gamma\).

If \(F\ne0\), take the maximum \(t>0\) of the ratios of its coefficients
to those of \(G\) on exceptional primes. Then \(tG-F\) is effective
and omits a prime achieving the maximum. A general point of that prime
lies on a curve contracted by \(q\) inside the prime and not contained
in \(\ssupp(tG-F)\), by taking sections of the positive-dimensional
fibre through the point. Thus
\(F\cdot\Gamma\leq tG\cdot\Gamma<0\), a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:recovery}]
Let \(p:W\to X\), \(q:W\to Y\) resolve a crepant birational map.
Write \(E_j\) for the exceptional divisors on \(X\) and \(c_j\) for
the codimension of \(Z_j\) in \(V\). Then
\[
 K_{X/V}=\sum_j(c_j-1)E_j.
\]
As explained in Lemma~\ref{l:graph}, the two relative canonical
divisors of \(W\) agree, so the \(p\)- and \(q\)-exceptional primes
are the same. The birational map is an isomorphism in codimension one.

\smallskip\noindent\emph{Step 1. Positivity on the surface coordinates.}
Choose a very ample \(H_Y\) on \(Y\) and let \(H_X\) be its strict
transform. The transformed linear system on \(X\) has no fixed prime
and defines an embedding on the common open of isomorphism.
Its pushforward \(H_V\) to \(V\) likewise has no fixed prime, and
its subsystem gives an embedding off a subset of codimension at least
two. Indeed the blowdown is an isomorphism off the centers and the
image under the blowdown of the discarded codimension-two subset has
codimension at least two. As line bundles,
\[
 \OO_X(H_X)\iso \beta^*\OO_V(H_V)\otimes
               \OO_X\Bigl(\sum_j a_jE_j\Bigr)
\]
for integers \(a_j\).

By the product formula for line bundles and \(\Pic^0(S_i)=0\),
\(\OO_V(H_V)\) is the external product of line bundles \(H_i\)
on the surfaces and one on \(B\). To see the splitting one factor at
a time, the restrictions to copies of \(S_i\) have constant class
in its discrete Picard scheme over the connected complementary
product. After removing this common class the restrictions are
trivial, so evaluation from the pushforward along \(S_i\) is an
isomorphism by cohomology and base change.

Each \(H_i\) has strictly positive degree on every irreducible curve
\(D\subset S_i\). The translates of \(D\) obtained by fixing all
remaining coordinates sweep out a prime divisor. A general translate
therefore meets the common open of embedding in a dense open of the
curve. The transformed sections restrict to a nonconstant linear
system there. A line bundle of degree at most zero on the normalization
of an integral projective curve cannot admit such a system.
Consequently \(H_V\) has positive degree on every nonconstant curve
contained in a fibre over \(B\).

\smallskip\noindent\emph{Step 2. Testing the contracted curves.}
Let \(\Gamma\) be contracted by \(q\), and suppose \(p(\Gamma)=D\)
is a curve. Equality of the canonical pullbacks gives \(K_X\cdot D=0\).
To prove verticality we use intersection numbers directly. Factoring
the pluricanonical map through \(Y\) as a rational map would not
by itself control a fibre above a point of indeterminacy.
If \(D\) is contained in any \(E_j\), verticality is part of the
hypothesis on its center. Otherwise the degrees of all \(E_j\)
on \(D\) are nonnegative, as is the degree of the pullback of \(K_B\).
Their sum with coefficients \(c_j-1>0\) on the exceptional terms
is zero. Ampleness of \(K_B\) gives verticality when the base is
positive dimensional. In either case,
\[
 E_j\cdot D=0\quad\text{for every }j.
\]
Indeed a curve contained in one exceptional divisor misses the others
and the remaining degree is forced to vanish. If \(\beta(D)\) were a
point then \(D\) would lie in a projective-space fibre with normal
line bundle \(\OO(-1)\), which is impossible. Step 1 gives
\(H_X\cdot D>0\).

\smallskip\noindent\emph{Step 3. Eliminating indeterminacy.}
For a general member of \(\lvert H_Y\rvert\) we have
\[
 p^*H_X=q^*H_Y+F
\]
with \(F\) effective and exceptional for both projections. In fact
the chosen member contains none of the finitely many images of
\(q\)-exceptional primes. Hence \(q^*H_Y\) is just the strict transform
of that member on \(W\), while \(p^*H_X\) contains its strict transform.
Step 2 says that \(F\) is nonnegative on \(q\)-contracted curves, with
strict positivity when \(p\) does not contract them. Lemma~\ref{l:negativity}
gives \(F=0\). Thus \(p\) is constant on each fibre of \(q\), using
connectedness of those fibres and the existence of a curve mapping
nontrivially whenever a projective fibre has positive-dimensional
image. The latter follows by successively cutting an irreducible
component by general ample sections.

The image of \((q,p)\) projects properly and quasi-finitely onto
the normal \(Y\), hence is isomorphic to \(Y\) by finite birationality.
This gives a birational morphism \(Y\to X\) with no exceptional prime.
Its Jacobian determinant has no zero divisor and so is everywhere
invertible, making the morphism \'etale, hence an isomorphism by
proper birationality. This proves the first assertion.

Under the projection conditions Proposition~\ref{p:proj} and
Lemma~\ref{l:graph} give a crepant map for every equivalence. By the
first assertion it is an isomorphism. The graph for the inverse is
the transpose since the kernel of the inverse has transposed support.
This proves the second assertion.
\end{proof}

\section{Numerically trivial canonical bundle}\label{s:cy}

Uehara calls the case \(N_X=2\dim X\) \emph{Calabi--Yau type}.
This is terminology for the support of a kernel. It imposes no
simple-connectivity condition. Uehara proves the abelian case in
\cite[Proposition~4.6]{Tri} by placing an ample twist between
Poincar\'e transforms, and the results for curves and surfaces in
\cite[Theorems~4.7 and 5.3]{Tri}. We will need the twist on an
abelian variety to respect an entire finite group of affine
automorphisms. We also need a compatible action on kernels coming
from the simply connected factors.

\begin{theorem}\label{t:cy}
For a smooth projective complex variety \(X\) of dimension \(n\) the
following conditions are equivalent.
\begin{enumerate}
\item \(K_X\equiv0\) numerically.
\item Some Fourier--Mukai autoequivalence of \(X\) has kernel with support
equal to \(X\times X\).
\item For each Fourier--Mukai partner \(Y\) there exists an equivalence
from \(X\) to \(Y\) with support equal to \(X\times Y\).
\end{enumerate}
In particular the answer to \cite[Problem~4.5]{Tri} is affirmative.
\end{theorem}

We first give the equivariance and descent arguments. Throughout this
section a linearization means a system of isomorphisms satisfying the
group cocycle condition. Invariance of an isomorphism class alone is
not sufficient.

\begin{lemma}[Finite descent]\label{l:desc}
Let \(f:Z\to X\) be a finite \'etale Galois cover with group \(G\).
Suppose an equivalence kernel on \(Z\times Z\) has a linearization
for the diagonal action of \(G\) in the derived category. Its functor
\(F\) induces an autoequivalence \(F_X\) of \(X\) such that
\(f^*F_X\simeq Ff^*\). If the kernel has full support, so does the
kernel of \(F_X\).
\end{lemma}
\begin{proof}
We recall the argument in this free-action setting, cf.\ \cite{Ploog}.
Use the category of objects of \(\D(Z)\) with isomorphisms
\(g^*E\simeq E\) in \(\D(Z)\) satisfying the cocycle identity,
and equivariant morphisms. The pullback from \(\D(X)\) to this
category is fully faithful. By adjunction and the projection formula,
the invariant part of the Hom space upstairs is the Hom space
downstairs, since averaging splits \(\OO_X=(f_*\OO_Z)^G\).
Every equivariant object \(E\) is a summand of the induction
\(\bigoplus_{g\in G}g^*E\simeq f^*f_*E\): the linearization maps
give the projection and the sum of their inverses divided by
\(\lvert G\rvert\) gives a section. Idempotents split in \(\D(X)\).
Thus every such object descends. A triangle downstairs is distinguished
if it becomes distinguished after pullback. Indeed complete its first
map to a cone downstairs, lift the comparison upstairs by the
triangle axiom and average the third map while fixing the first two.
The averaged map of triangles is still an isomorphism since the first
two maps are. It descends by full faithfulness.

The diagonal linearization and base change for each group element
give \(g^*F\simeq Fg^*\) compatibly with multiplication. Consequently
\(F\) acts on equivariant objects. The induced functor is fully
faithful, and a linearization on any image pulls back uniquely over
an underlying preimage by full faithfulness. This proves essential
surjectivity. Exactness follows by the triangle observation above.

For \(x\in X\), pullback of \(\OO_x\) is the direct sum of the
skyscrapers over all lifts. When the kernel has full support every
one of their transforms has support \(Z\), hence the descended object
has support \(X\). The assertion follows from Lemma~\ref{l:relation}.
\end{proof}

\begin{lemma}[The abelian factor]\label{l:ab}
Let a finite group act by affine automorphisms on an abelian variety
\(A\). There exists a full-support autoequivalence kernel with a
linearization for the diagonal action.
\end{lemma}
\begin{proof}
Write \(g(x)=a_g(x)+t_g\), with \(a_g\) an automorphism fixing the
origin. On \(\widehat A\) take the left action
\(b_g=\widehat{a_g^{-1}}\). For any ample line bundle \(L_0\) on
\(\widehat A\), the tensor product \(L=\bigotimes_{g\in G}b_g^*L_0\)
is ample and has the permutation linearization. Write \(\mathcal P\)
for the Poincar\'e bundle rigidified along both origins. It has a
linearization for \((a_g,b_g)\). Indeed the universal property and
the inverse dual action give the isomorphisms, and preserving the
rigidifications removes scalar ambiguity and enforces the cocycle.

Let \(p,\widehat p\) be the two projections from \(A\times\widehat A\).
The bundle
\[
 U=Rp_*(\mathcal P\otimes\widehat p^*L)
\]
is in degree zero, locally free of positive rank by Kodaira vanishing,
Riemann--Roch and base change. Each fibre computes cohomology of an
ample line bundle twisted by a degree-zero line bundle. The preceding
linearizations give a linearization of \(U\) for \(a_g\).
For \(\delta(x,y)=x-y\), the kernel
\[
 \delta^*U[\dim A]
\]
therefore has a diagonal linearization for the original affine
action, since \(\delta(gx,gy)=a_g\delta(x,y)\). It has full support.
By Mukai duality \cite{Mukai} it is the convolution of the Poincar\'e
equivalence to \(\widehat A\), tensoring by \(L\), and the inverse
Poincar\'e equivalence. Indeed the inverse kernel is the transposed
dual shifted by \(\dim A\), and the two Poincar\'e factors multiply
to the family for \(x-y\) by rigidified additivity. This proves the
claim, including the trivial zero-dimensional case.
\end{proof}

\begin{lemma}[The simply connected factors]\label{l:sc}
Let \(Z_0\) be a product of irreducible holomorphic symplectic
manifolds and simply connected strict Calabi--Yau manifolds of
dimension at least three, all projective. Suppose a finite group
acts by permutations of the factors and isomorphisms between
corresponding factors. Then \(Z_0\) admits a full-support
autoequivalence kernel linearized for the diagonal action.
\end{lemma}
\begin{proof}
On a strict Calabi--Yau factor \(D\), the structure sheaf is spherical:
its graded endomorphisms have dimension one in degrees zero and
\(\dim D\) and vanish otherwise, and \(\omega_D\iso\OO_D\).
Use the spherical twist \cite{ST} with kernel
\[
 K_D=\operatorname{Cone}(\OO_{D\times D}\to\OO_{\Delta_D})
       \iso \mathcal I_{\Delta_D}[1].
\]
This kernel is preserved up to isomorphism under simultaneous
transport on the two copies of \(D\).

On an irreducible holomorphic symplectic factor \(D\) of dimension
\(2l\), including a K3 surface, the structure sheaf is a
\(\PP^l\)-object. Its graded endomorphism algebra
\(H^*(D,\OO_D)=\C[h]/(h^{l+1})\) is generated in degree two
by the class of the conjugate symplectic form, by the holonomy
description of the holomorphic forms. The canonical bundle is trivial.
Use the projective twist \cite[Proposition~2.6]{HT}. In this case
its kernel is the double cone
\[
 C_D=\operatorname{Cone}
 \left(\OO_{D\times D}[-2]\xrightarrow{\,p_1^*h-p_2^*h\,}
                   \OO_{D\times D}\right),\qquad
 K_D=\operatorname{Cone}(C_D\longrightarrow\OO_{\Delta_D}).
\]
The second arrow extends restriction to the diagonal. It exists
because the difference vanishes on the diagonal, and is unique
because \(\Hom(\OO_{D\times D}[-1],\OO_{\Delta_D})
=H^1(D,\OO_D)=0\). An isomorphism between two factors of this type
takes \(h\) to a nonzero scalar multiple. Rescaling the first term of
the inner cone and leaving the middle term fixed gives an isomorphism
of the cones carrying the diagonal arrow to the corresponding arrow
by uniqueness. Thus the isomorphism class of \(K_D\) is transported
correctly even for automorphisms acting nontrivially on \(h\).

For both types the lowest nonzero cohomology sheaf of \(K_D\) is
\(\mathcal H^{-1}(K_D)=\mathcal I_{\Delta_D}\). For the double cone
this follows from \(\mathcal H^0(C_D)=\OO_{D\times D}\), vanishing
below degree zero and surjectivity of the diagonal restriction.
In particular both kernels have full support.

Reorder the factors of the product square and take the external
product \(K\) of the \(K_D\). It gives an equivalence since the
external product of the inverse kernels is its convolution inverse.
If there are \(s\) factors, the lowest cohomology sheaf is
\[
 \mathcal H^{-s}(K)=\boxtimes_D\mathcal I_{\Delta_D}.
\]
This follows by the K\"unneth formula over the ground field.
Fix this identification once. The sheaf on the right has a genuine
linearization by transport of the diagonal ideals and ordinary
permutation of their tensor factors. Its automorphisms are scalars:
it is torsion free of rank one, and off a subset of codimension at
least two it is the structure sheaf, so the scalar function there
extends by normality. Also \(K\) itself has only scalar automorphisms,
by convolution with its inverse and
\(\operatorname{End}(\OO_{\Delta_{Z_0}})=\C\).

For every group element there is an isomorphism of the pulled-back
kernel to \(K\) by the preceding factorwise construction and symmetry
of the external product. Normalize it by a unique scalar to induce
the prescribed isomorphism on \(\mathcal H^{-s}(K)\). The two
isomorphisms in each cocycle identity now agree on that sheaf and
therefore agree on \(K\). This argument also absorbs the signs from
permuting shifted complexes. For an empty product use the identity
kernel on a point.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:cy}]
Numerical triviality implies vanishing of the real first Chern class
by the identification of numerical and real homological equivalence
for divisors. Use a Ricci-flat K\"ahler metric and the
Beauville--Bogomolov decomposition \cite{Beau,Yau}. We recall why
one can take a finite \'etale Galois cover
\[
 Z=A\times Z_0\longrightarrow X
\]
with deck actions of the exact forms in Lemmas~\ref{l:ab}
and~\ref{l:sc}. The universal cover splits isometrically and
holomorphically as a Euclidean factor and simply connected compact
irreducible nonflat factors of special unitary or symplectic holonomy.
By uniqueness of the de Rham decomposition each deck isometry
preserves the Euclidean factor and permutes the other factors by
isometries. The compact factors have no holomorphic vector fields,
so their groups of holomorphic isometries are finite by compactness.
After passing to a finite-index subgroup the action on these factors
is trivial. On the Euclidean space the resulting group acts discretely
and cocompactly, and its translation lattice has finite index by
Bieberbach's theorem. Taking the normal core of this lattice in the
original deck group leaves a full lattice of translations acting
trivially on \(Z_0\). This gives the desired cover, projective by
finiteness over a projective variety. In particular the torus is
abelian and its residual deck actions are affine. The holomorphic
maps here are algebraic by projectivity.

Take the external product of the two linearized equivalence kernels
using the same deck group on both parts. Its support is \(Z\times Z\).
Lemma~\ref{l:desc} proves (2), and Theorem~\ref{t:ue} gives (3).
Condition (3) implies (2) by taking \(Y=X\). Finally a full-support
kernel has a cohomology sheaf of positive generic rank on
\(X\times X\). Taking determinants in \eqref{eq:serre} as in
Lemma~\ref{l:graph} gives
\(p_1^*\omega_X^k\iso p_2^*\omega_X^k\) for some \(k>0\).
Restriction to a slice gives \(\omega_X^k\iso\OO_X\), proving (1).
\end{proof}

\begin{corollary}
If \(K_V\equiv0\) and \(\dim V=n\geq2\), blowing up one point changes
the Fourier--Mukai support dimension from \(2n\) to \(n\).
\end{corollary}
\begin{proof}
The preceding proof shows that \(K_V\) is torsion. Apply
Theorem~\ref{t:point}.
\end{proof}

\section{Identifying the centers and the surface maps}\label{s:identify}

For the application we need a concrete isomorphism test as well
as absolute reconstruction. In particular an isomorphism of the
underlying varieties is not given with any chosen blowdown. We
record the argument also for several rounds of nested centers.

\begin{proposition}\label{p:center}
Use \(M,B,V\) as in the introduction. At the first round blow up a
disjoint union of smooth connected vertical centers of codimension at
least two. Over each original center one may make further blowups in
a chain, each new center smooth, connected, of codimension at least
two and inside the immediately preceding exceptional divisor in that
chain. The lengths may vary. Suppose the first centers satisfy the
projection conditions.

For two varieties obtained this way with the same ambient product,
derived equivalence, \(K\)-equivalence and isomorphism are equivalent.
Each requires an automorphism of \(V\) that matches the first centers
and lifts successively to match the later centers. Such an automorphism
splits into a base automorphism, a permutation of isomorphic surface
factors and individual surface isomorphisms.
\end{proposition}

\begin{proof}
By Proposition~\ref{p:proj} and Lemma~\ref{l:graph}, derived equivalence
gives a crepant birational map. We analyze any such map with projections
\(p:W\to X,\ q:W\to Y\) from a common resolution. The complete
systems of sufficiently divisible canonical pullbacks coincide. By
\eqref{eq:fixed} and the projection formula their fixed parts give
\begin{equation}\label{eq:equal}
 p^*K_{X/V}=q^*K_{Y/V}.
\end{equation}
The remaining systems identify the maps to \(B\) up to an
automorphism of \(B\), since for positive-dimensional \(B\) the
moving system embeds the base. For \(B\) a point this is automatic.

The induced birational map on the ambient products therefore
identifies their generic fibres. On a product of K3 surfaces over
an algebraically closed field of characteristic zero every birational
self-map is an automorphism of the stated product form, as in
\cite[Section~6]{Iso}. Here are details. A birational map acts
invertibly on the space of regular two-forms by pullback, since a
rational map to a proper variety is defined in codimension one
and regular forms on a smooth variety extend across codimension two.
The volume forms of the factors give a basis since the factors
have no regular one-forms. The nonzero forms with square zero are
precisely the nonzero vectors on the individual factor lines, by
linear independence of the pairwise wedge products. Thus the
pullback permutes those lines. Their kernels on the common open of
isomorphism recover the tangent spaces along the complementary
products. Each projected map has zero differential along the other
factors, so it factors rationally through its corresponding surface.
Indeed on a geometric generic fibre the map is constant by
characteristic zero, and geometric integrality makes the field of
the base relatively algebraically closed in its function field.
Applying the same argument to the inverse gives birational maps of
K3 surfaces, which are isomorphisms by uniqueness of minimal smooth
models of surfaces of nonnegative Kodaira dimension.

We may apply this argument over an algebraic closure of \(\C(B)\).
No varying surface isomorphism is introduced. For two fixed complex
K3 surfaces the isomorphism scheme is locally of finite type and its
tangent space at an isomorphism is zero by vanishing of vector fields.
Every geometric point over an extension of \(\C\) therefore comes
from \(\C\). This follows also by taking the corresponding graphs
in a Hilbert scheme of fixed polynomial. Thus the birational map
on \(V\) is a regular product automorphism.

Identify the ambient products by this automorphism. The maps from
\(W\) to the identified product agree by separatedness. The common
image of the supports in \eqref{eq:equal} recovers the union of
first centers, hence each connected component. Suppose the first
\(j\) rounds have been identified with common model \(V_j\), where
a round performs the next blowup of each still active chain. The two
maps \(W\to V_j\) agree, again by separatedness. Subtract the
pullback of \(K_{V_j/V}\) on both sides of \eqref{eq:equal}. The
remainders are the pullbacks of the relative canonical divisors over
\(V_j\). Their supports have as image exactly the union of the next
centers since each later center lies over the next one and all
exceptional discrepancies are positive. This detects the end of a
chain as well. The centers are reduced, so agreement as sets gives
agreement as subschemes. Functoriality of blowup lifts the
identification through the next round. Conversely any matching
automorphism lifts to an isomorphism, proving all claims.
\end{proof}

\begin{remark}
For several rounds the proposition restricts both partners to the
given class. In Step 2 of the proof of Theorem~\ref{t:recovery} the
disjointness of the exceptional divisors was needed to conclude that
their individual degrees vanish. Intersecting exceptional divisors
would allow cancellation. The comparison in Proposition~\ref{p:center}
instead uses the given presentations on both sides.
\end{remark}

\section{A system in which the signs are forced}\label{s:sign}

We describe precisely the prior input and how to change its
geometric realization. The new ingredient here is that the actual
system used for universality propagates the sign of a real determinant.
This permits disjoint centers throughout.

\subsection*{The two inputs from the earlier construction}

A \emph{label} is a parametrized rational curve. At one vertex there
are two labels \(C_i,D_i\) on a K3 surface \(S_i\) over \(\Q\).
Both curves are smooth, rational over \(\Q\) and disjoint. Write
\(g_\lambda\) for the projectivity on label \(\lambda\) induced by
an automorphism preserving the two curves individually.

We use the following facts from \cite[Theorem~B and
Sections~3--5]{Iso}. Given two pairs
\((A_1,B_1),(A_2,B_2)\) of rational projectivities, each pair with
no common geometric fixed point, the surface can be chosen so that
its full geometric ordered stabilizer is generated by three
involutions \(\tau_1,\tau_2,\tau_3\) defined over \(\Q\). Its
symplectic subgroup consists of the even words. With the prescribed
parametrizations the restrictions of \(\tau_2\tau_1,\tau_3\tau_1\)
are \(A_j,B_j\) on the \(j\)-th curve respectively. In particular
the set of possible pairs of symplectic restrictions is exactly
\[
 \langle (A_1,A_2),(B_1,B_2)\rangle
       \ \subset\ \PGL_2(\Q)\times\PGL_2(\Q).
\]
The precise choices of these generators matter in the sign argument.
The construction by the three deck involutions in that paper, not
just an abstract isomorphism of the stabilizer group, supplies them.

The second input from \cite[Sections~7--10]{Iso} is a fixed finite
system of these paired groups, with the following operations. Along
a directed edge from label \(\lambda\) to label \(\nu\) one imposes
\begin{equation}\label{eq:edge}
 g_\nu=u g_\lambda u^{-1}
\end{equation}
for a fixed \(u\in\PGL_2(\Q)\). An initial label is pinned to the
identity. The values on one output label \(\mu\) form a normal subgroup
\(N\) of a free rank-two group \(F\subset\PGL_2(\Q)\) with the following
properties:
\begin{enumerate}
\item \(N\) is normally generated by a fixed finite list of words.
The word problem of \(F/N\) is computably enumerable complete, and
equality of words in \(F/N\) is a universal computably enumerable
equivalence relation.
\item The stabilizer of \(1\in\PP^1(\Q)\) in \(F\) is trivial.
\end{enumerate}
The first statement is the group input of \cite[Theorem~9.9]{Iso},
with its realization by the pinned relation of Section~8 there.
For the second see \cite[Lemma~8.2]{Iso}. We check the action
at \(1\) below. The group presentation and Picard-number theorems
in that work are imported results, not consequences of the
support-dimension argument.

\subsection*{Which vertices occur}

Write \(G=\PGL_2(\Q)\). Using matrices up to scalar, set
\[
 a=\begin{pmatrix}1&2\\0&1\end{pmatrix},\quad
 b=\begin{pmatrix}1&0\\-2&1\end{pmatrix},\quad
 c=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\quad
 d=\begin{pmatrix}1&4\\0&1\end{pmatrix}.
\]
Put \(\Gamma=\langle a,b\rangle\), \(x=b\), \(z=a^2\),
\(F=\langle x,z\rangle\), \(e=cdc\), \(K=\langle ed,d\rangle\).
The groups \(\Gamma,F,K\) are free on the displayed pairs, as
in \cite[Section~8]{Iso}. When the first pair freely generates,
the subgroup of \(G\times G\) generated by the two paired generators
is the graph of the homomorphism given by the second pair. The
following table lists the graph vertices needed for the pinned
construction.
\[
\begin{array}{c|c|c}
 \text{map}&\text{first pair}&\text{second pair}\\ \hline
 V^{\pm1}&(a,b)&(a,a^{\pm2}b)\\
 I&(a,b)&(a,b^{-1})\\
 J&(a,b)&(a^{-1},aba^{-1})\\
 \phi&(a,b)&(c,d)\\
 \kappa&(ed,d)&(x,z)
\end{array}
\]
Reversing a relation exchanges the sides. Each pair has no common
fixed point: for the free pairs this follows from nonsolvability,
since a point stabilizer is triangularizable, and \(c,d\) have
disjoint fixed sets. Every listed generator has positive real
determinant and every pair contains a nonidentity parabolic.

For clarity we verify why this list suffices, tracing the construction
rather than inferring the claim from the existence of an unspecified
system. Let \(s(t)=2/t\) and denote conjugation by \(s\) by \(R\)
where it is defined on the indicated subgroups. The index-two subgroup
\(L\subset\Gamma\) of even \(a\)-exponent has Schreier basis
\(x,y=aba^{-1},z\). Conjugation gives
\[
 R(x)=z^{-1},\qquad R(z)=x^{-1},\qquad R(y)=yzx.
\]
The retraction \(q:L\to F\) fixing \(x,z\) and killing \(y\) has
graph realized by the consecutive maps \(J,R,\phi,\kappa\).
Indeed \(J\) preserves \(L\), and \(R\) normalizes \(L\).
The map \(\phi(a)=c,\phi(b)=d\) has
\(\phi(x)=d,\ \phi(y)=e,\ \phi(z)=1\) and \(\phi^{-1}(K)=L\):
its image on \(L\) equals \(K\), and the coset \(cK\) is disjoint
from \(K\) since \(c\) has order two and \(K\) is free.
The domain condition on the final map consequently forces membership
in \(L\) before \(R\) as well. Applying the maps to the three basis
elements gives \(q(x)=x,\ q(y)=1,\ q(z)=z\).

For each relator the construction of \cite[Section~8]{Iso} takes the
converse of the graph of \(q\), then a word in
\(V,V^{-1},I,R\), then the graph of \(q\). The \(R\)'s are ordinary
conjugation edges. The resulting relation is equality modulo the
normal closure of that relator. The specific word construction and
the choice of relators are precisely the cited group-theoretic input.
Composition of these relations connects the output of each to the next
input by an identity edge. It imposes equality modulo the product of
the normal subgroups, since a product expression for a difference
gives intermediate representatives and conversely. That product is
the normal closure of the union. Pinning the first input to the identity
therefore realizes \(N\) on the last label. All copies of graph
vertices are taken fresh. Thus the vertices form a connected chain,
and joining edges run between distinct vertices. This also explains
why an extra vertex for a conjugation is unnecessary.

\begin{lemma}[Propagation of sign]\label{l:sign}
For this system the allowed tuples are unchanged if one permits
the full ordered stabilizer at every vertex in place of the
symplectic subgroup.
\end{lemma}
\begin{proof}
For a real projectivity \(g\) put
\(\eps(g)=\operatorname{sign}\det(\tilde g)\) for a matrix
representative \(\tilde g\). This is well defined since a scalar
multiplies its determinant by a square. All the geometric restrictions
under consideration are rational, even though the comparison is over
\(\C\).

On either curve the restriction of \(\tau_1\) conjugates both
generators to their inverses:
\(\tau_1(\tau_j\tau_1)\tau_1=(\tau_j\tau_1)^{-1}\).
One of the generators is a nonidentity real parabolic. After real
conjugation it is \(t\mapsto t+\alpha\) for \(\alpha\ne0\).
A projectivity inverting this translation fixes its unique fixed
point \(\infty\), so it has form \(t\mapsto u t+v\).
Conjugation changes the translation length to \(u\alpha\), whence
\(u=-1\). Thus \(\tau_1\) has sign \(-1\) on either curve. As
the two products with \(\tau_1\) have positive determinant, both
other involutions also have sign \(-1\) on either curve.

It follows that at each vertex the signs agree on the two labels
and equal the parity character. This uses the ordered stabilizer
description, so it applies to all automorphisms preserving the two
curves. Equation~\eqref{eq:edge} preserves sign regardless of the
sign of the conjugator. The initial pin has positive sign.
Connectedness gives positive sign at every vertex, which is exactly
the symplectic condition.
\end{proof}

\begin{remark}
A general system of marked K3 surfaces need not satisfy the
parabolic and connectedness conditions. Retaining a symplectic
constraint for arbitrary data would require another argument.
The sign here is evaluated on the rational restrictions of the
geometric stabilizers, and is independent of a choice of real
structure on any object in a derived category.
\end{remark}

\subsection*{The output orbit}

For the reader wishing to check the precise reduction, the stabilizer
of \(1\) in \(\Gamma\) is generated by \(ab\). In fact
\(H=\left(\begin{smallmatrix}1&0\\1&1\end{smallmatrix}\right)\)
takes \(\infty\) to \(1\). Conjugating integral translations by \(H\)
gives the stabilizer in \(\mathrm{PSL}_2(\mathbb Z)\).
The generators of \(\Gamma\) are congruent to the identity modulo two,
so only even translation lengths can occur. Translation by \(-2\)
gives \(ab\) projectively. Odd powers of \(ab\) are outside \(L\),
and \((ab)^2=yzx\). Every nonzero power of this last word has nonzero
\(y\)-exponent and so lies outside \(F\). Thus the map
\(u\mapsto u(1)\) is injective on \(F\). Normality gives
\begin{equation}\label{eq:univ}
 v(1)\in N u(1)\quad\Longleftrightarrow\quad
 vu^{-1}\in N\quad\Longleftrightarrow\quad uN=vN.
\end{equation}
Consequently the orbit relation is universal on rational parameters
and the class of \(1\) is computably enumerable complete. The upper
bound follows by enumerating products of conjugates of the fixed
normal generators. The distinction between completeness of one class
and universality of an equivalence relation is preserved by
\eqref{eq:univ}.

\section{The family in each Kodaira dimension}\label{s:family}

\subsection*{Constructing one round of disjoint centers}

Let \(S_1,\ldots,S_m\) be the surfaces for the consecutive vertices
above. Include one further K3 factor \(T\) over \(\Q\) with trivial
geometric automorphism group and a Zariski dense set of rational
points, as supplied by van Luijk \cite[Theorem~1.6]{Luijk}.
This factor is not geometrically isomorphic to any \(S_i\), as
the latter have nontrivial deck transformations. Set
\[
 M=T\times\prod_{i=1}^m S_i.
\]
For \(h=0\) take \(B\) to be a point. For \(h>0\) choose an odd
integer \(d>h+2\) and put
\[
 B=\{t_0^d+\cdots+t_{h+1}^d=0\}\subset\PP^{h+1}_{\Q},
 \qquad b_*=[1:-1:0:\cdots:0].
\]
This smooth geometrically integral hypersurface has ample canonical
bundle \(\OO_B(d-h-2)\) by adjunction and a rational point \(b_*\).
For a point base use that point as \(b_*\). The ambient variety
is \(V=M\times B\).

Every center below has \(B\)-coordinate \(b_*\) and a fixed
\(T\)-coordinate. Choose a different rational point of \(T\) for
each center. Leave all unspecified coordinates free. At an edge
between two vertices we use the actual two surface factors associated
to the vertices. The construction of Section~\ref{s:sign} makes
them distinct.
\begin{enumerate}
\item For each \(i\), impose membership of the \(i\)-th coordinate in
\(C_i\) and in \(D_i\) at two separate levels of \(T\).
\item On the pinned curve prescribe its points \(0,1,\infty\) at
three separate levels.
\item For each directed edge impose the graph of \(u\) between the
two indicated curves, with their chosen parametrizations.
\item Finally prescribe the point \(p\) on the curve labeled \(\mu\)
at its own level.
\end{enumerate}
The first three sets of centers are fixed. Let \(W_*\) denote the
blowup in their union. Write \(Z_p\subset W_*\) for the last center,
using the identification with the original product near its level.
Let \(X_p=\bl_{Z_p}W_*\). These are one-round blowups because all
the initial centers, including the last one, are disjoint. In
particular the \(T\)-coordinate separates the centers even though
they are in a single fibre over \(B\).

Each center is smooth and geometrically connected and has codimension
at least two. For \(T\) we have point projections and for each \(S_i\)
two disjoint negative curves, of square \(-2\) by adjunction. Both
\(W_*\) and each \(X_p\) satisfy Theorem~\ref{t:recovery}. The centers
\(Z_p\) form a smooth closed family over the entire projective line
given by the graph of the chosen parametrization times the remaining
surface factors. Relative blowup therefore gives a smooth projective
family with geometrically integral fibres over \(\PP^1_{\Q}\).
Indeed in relative smooth coordinates a smooth center is cut out by
a subset of the coordinates, so these assertions and compatibility
with formation of fibres follow on the ordinary blowup charts.

\begin{lemma}\label{l:label}
For rational \(p,q\) we have
\[
 (X_p)_{\C}\iso (X_q)_{\C}
 \quad\Longleftrightarrow\quad q\in Np
 \quad\Longleftrightarrow\quad X_p\iso_{\Q}X_q.
\]
The automorphism group of \((W_*)_{\C}\) preserves the collection
of subvarieties \(Z_p\) and induces on their parameter line exactly
the group \(N\).
\end{lemma}
\begin{proof}
By Proposition~\ref{p:center} every isomorphism comes from a product
automorphism matching the centers. The \(B\)-map fixes \(b_*\) because
the union of the centers projects to that point. It has no other
effect on the constraints. The \(T\) factor is fixed pointwise
by its rigidity and cannot be permuted with another surface.
Consequently all the levels are fixed individually. The single-curve
centers distinguish all the other factors and force their maps to
preserve the two curves in order. Indeed the projection of such a
center is a proper curve on exactly one of the nonlevel factors.
The three point marks force the initial projectivity to be the
identity. The image of a graph of \(u\) under the two restrictions
is the graph of \(g_\nu u g_\lambda^{-1}\), giving precisely
\eqref{eq:edge}.

Lemma~\ref{l:sign} now gives the original symplectic system.
Conversely any solution lifts by the ordered stabilizer description,
using the identity on \(T\) and \(B\). The lifts are defined over
\(\Q\) because the deck generators and all parametrizations are.
The output action on the last center takes \(Z_p\) to \(Z_{g_\mu(p)}\).
Omitting the last center gives exactly the asserted action for
\(W_*\). Including it imposes \(g_\mu(p)=q\). Lifting the matched
blowups proves both equivalences.
\end{proof}

\subsection*{Fields and invariants}

\begin{lemma}\label{l:fields}
Suppose two smooth projective varieties over \(\Q\) become
\(K\)-equivalent, or have equivalent linear derived categories,
over a characteristic-zero extension field \(k\). Then the same
respective comparison holds over \(\C\).
\end{lemma}
\begin{proof}
For \(K\)-equivalence take the common smooth projective birational
model, the two maps, rational inverses on open sets, and the
identity of the canonical pullbacks. They descend to a finitely
generated subfield of \(k\) over \(\Q\), enlarging it for the finite
data of the open sets and the identities. This uses only finite
presentation, with smoothness checked by faithfully flat descent.

For the derived statement apply \cite[Theorem~2.2]{Orl} over the
ground field to the equivalence and its inverse, which both have
adjoints. Their perfect kernels have convolution products isomorphic
to the diagonal kernels in both orders by uniqueness. All these data
descend to a finitely generated subfield. Here are details of the
finiteness assertion. On smooth projective varieties bounded coherent
complexes admit bounded vector bundle representatives, by the
resolution property and regularity. The bundles, differentials,
gluing maps and identities descend using a finite affine cover.
After this descent the convolutions are perfect and commute with
field extension by flat base change. Morphism spaces of perfect
complexes commute with field extension by the same base change for
their derived Hom complexes and properness. Thus each of the two
isomorphisms of convolution products and its inverse is specified by
finitely many scalar coefficients. Adjoin these coefficients.
The inverse identities hold by faithful flatness. This argument
descends kernels and their identities rather than an infinite
collection of values of a functor.

Finally embed the finitely generated field in \(\C\) over \(\Q\),
using a transcendence basis and algebraic closure of \(\C\).
Base change of the descended data proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:univ}]
Theorem~\ref{t:recovery} and Lemma~\ref{l:label} identify the three
relations over the indicated fields. A rational isomorphism base
changes to an isomorphism over every extension. The converse for
either comparison follows from Lemma~\ref{l:fields}. Universality
and the complete class follow from \eqref{eq:univ}. If presentation
by equations is desired, fix once a projective embedding of the
family into projective space over the parameter line. Specializing
its finite list of bihomogeneous equations at the given rational
parameter gives such an input.

The canonical systems in \eqref{eq:fixed} show that the Kodaira
dimension is \(h\), also for \(h=0\). The fibres are birational
to \(V\). The complex manifolds are diffeomorphic by proper smooth
local triviality over the connected complex parameter line. For
\(h\geq2\), \(B\) is simply connected by the Lefschetz hyperplane
theorem. The product of the K3 surfaces is simply connected.
Blowing up in smooth centers of complex codimension at least two
preserves simple connectivity in this situation. A loop upstairs
can be displaced off the exceptional divisors. A bounding disk for
its image downstairs can be chosen transverse to the centers rel
boundary and thus disjoint from them by real codimension at least
four. Lifting that disk suffices.

The last center is isomorphic to the product \(Z\) of the \(m-1\)
other nonlevel K3 surfaces. Its codimension is \(h+4\), from the
fixed \(B\)-coordinate, the fixed \(T\)-coordinate and one surface
point. By Orlov's blowup formula \cite[Theorem~4.3]{Blow} the ordered
components of a semiorthogonal decomposition of \(\D(X_p)\) are
equivalent to
\[
 \underbrace{\D(Z),\ldots,\D(Z)}_{h+3\ \text{copies}},\quad \D(W_*).
\]
Equivalence of the separate components imposes no identification
of their gluing functors. This gives the last assertion.
\end{proof}

\section{Autoequivalences of one fixed variety}\label{s:orbits}

For a closed subset \(A\subset X\), write \(\D_A(X)\) for the full
subcategory of objects whose cohomology is supported in \(A\).
This includes all infinitesimal thickenings of the reduced subset.
We study the action on these subcategories and not only on the
ordinary points of the variety.

\begin{proposition}\label{p:split}
For \(X\) satisfying Theorem~\ref{t:recovery} with the projection
conditions, the map
\[
 \rho:\Auteq\D(X)\longrightarrow\Aut(X),\qquad
 \Phi\longmapsto g_\Phi
\]
is a split surjective homomorphism. For closed subsets \(A,B'\subset X\)
one has
\[
 \exists\Phi:\Phi(\D_A(X))=\D_{B'}(X)
 \quad\Longleftrightarrow\quad
 \exists g\in\Aut(X):g(A)=B'.
\]
For a closed point \(x\), there is an autoequivalence carrying
\(\OO_x\) into \(\D_{B'}(X)\) if and only if the automorphism orbit
of \(x\) meets \(B'\).
\end{proposition}
\begin{proof}
The graph component gives a regular automorphism by
Theorem~\ref{t:recovery}. For two equivalences \(\Phi,\Psi\), take
the dense open where the first sends skyscrapers to shifts of
skyscrapers, intersected with the inverse image under \(g_\Phi\)
of the analogous dense open for the second. Their composite there
has point map \(g_\Psi g_\Phi\). Hence the recovered automorphisms
compose, as equality on a dense open suffices. Pushforward by
automorphisms is a section.

For every closed \(x\), including points outside that open, the
full support of \(\Phi(\OO_x)\) contains \(g_\Phi(x)\) by the
closed-graph observation following Lemma~\ref{l:graph}. If the
two support subcategories are matched, this gives \(g_\Phi(A)\subseteq
B'\). Apply the same assertion to the inverse for equality. The
point statement uses only the inclusion. Conversely pushforward by
the given automorphism works for each assertion.
\end{proof}

\begin{theorem}\label{t:fixed}
Take \(W_* \) and \(Z_p\) from Section~\ref{s:family} over \(\C\).
\begin{enumerate}
\item The orbit relation of \(\Auteq\D(W_*)\) on the subcategories
\(\D_{Z_p}(W_*)\), \(p\in\PP^1(\Q)\), is universal computably
enumerable. There is one fixed skyscraper whose orbit meets
\(\D_{Z_p}(W_*)\) for a computably enumerable complete set of \(p\).
\item The group \(\Auteq\D(W_*)\) admits the free group of countably
infinite rank as a retract. In particular it surjects onto every
countably generated group and its abelianization has a free abelian
direct summand of countably infinite rank.
\item For \(h=0\) or \(h\geq2\) the autoequivalence group of this
example is countable.
\end{enumerate}
\end{theorem}

\begin{proof}
By Lemma~\ref{l:label} and Proposition~\ref{p:split} the orbit
condition on the subcategories is precisely \(q\in Np\).
For the fixed skyscraper take any point of \(Z_1\). Every
automorphism takes that point to the subvariety with the corresponding
output label. Since the \(Z_p\) are disjoint, the point-orbit
condition is exactly \(p\in N1\).

The two surjections to \(\Aut(W_*)\) and then to \(N\) give a
surjection to the subgroup \(N\leq F\). This subgroup is free by
Nielsen--Schreier. It cannot be finitely generated. For a fixed
finite generating list of a subgroup of a finite-rank free group,
membership is decidable: make a finite based bouquet of loops labeled
by the words, provide inverse directed edges, and fold equally labeled
edges from the same vertex until deterministic. Each fold preserves
the subgroup read at the basepoint since the identified vertices
were joined by a path with freely trivial label. In the resulting
graph cancellation of inverse letters preserves the endpoints of
paths by determinism. Testing if the reduced input labels a closed
based path decides membership. Here membership in \(N\) would decide
the word problem of \(F/N\), a contradiction. Thus \(N\) has countably
infinite rank. Choose lifts of a free basis to split the surjection.
The assertions on quotients and abelianization follow.

For the countability assertion, \(H^1(W_*,\OO)=0\) by simple
connectivity and Hodge theory. There are no vector fields on \(W_*\).
A vector field restricts through the blowdown off the centers and
extends on \(V\) across codimension at least two. The K3 factors
have no vector fields, and the positive-dimensional canonically
polarized base has finite automorphism group in characteristic zero.
For any equivalence kernel \(P\) on \(W_*\times W_*\), convolution
with its inverse yields
\[
 \Ext^1(P,P)\iso
 \Ext^1(\OO_{\Delta_{W_*}},\OO_{\Delta_{W_*}})=0
\]
by the local-to-global Ext sequence for the diagonal. The two
possible terms in total degree one are exactly the groups just
shown to vanish.

To see explicitly that this implies countability here, spread the
perfect kernel to a family of perfect complexes over a nonempty
affine scheme of finite type over \(\overline{\Q}\), using a finite
complex of vector bundles and its gluing data. The variety itself is
defined over \(\Q\). The given kernel occurs at a complex point after
base extension of the parameter scheme to \(\C\). It is locally
constant up to isomorphism near this point. Indeed push the relative
derived Hom from the constant \(P\) to the family down to the
parameter space. This is a perfect complex compatible with derived
base change. Split off unit entries of its differentials in a finite
free representative near the given point. Since the degree-one
fibre cohomology vanishes, the remaining degree-one term vanishes
locally. The identity in degree zero lifts to a local cocycle, hence
over a smaller affine neighborhood to a morphism from the constant
family. Properness permits removing the image of the support of
its cone. This yields the claimed local isomorphism.

Every nonempty open of a finite type scheme over \(\overline{\Q}\)
after extension to \(\C\) contains an \(\overline{\Q}\)-point:
on an affine open, express the defining function of a nonempty
principal open as a finite linear combination of functions over
\(\overline{\Q}\) with coefficients linearly independent over
\(\overline{\Q}\), then use density of closed points downstairs.
Thus \(P\) is isomorphic to a kernel obtained by base change from
\(\overline{\Q}\). There are countably many such finite descriptions,
which proves (3).
\end{proof}

\section{Scope and examples}

\paragraph{A K3 surface with a point blown up.}
The point condition alone applies, regardless of Picard number.
Higher products behave similarly when blown up at a single point:
the same center tests all projections. This illustrates both
Theorems~\ref{t:point} and~\ref{t:recovery}. The first alone gives a
crepant birational map. The second excludes different smooth
projective models related by such a map.

\paragraph{An extra support component.}
Suppose a K3 surface contains a smooth rational curve \(C\), and blow
up a point off \(C\). Its strict transform is still a \((-2)\)-curve.
On the blowup the sheaf \(\OO_C\) is spherical: its sheaf Ext groups
in degrees zero and one are \(\OO_C\) and \(\OO_C(-2)\), and the
restriction of the canonical bundle is trivial by adjunction.
The spherical twist therefore exists \cite{ST}. Off \(C\) it fixes
skyscrapers. Its kernel contains the diagonal and also \(C\times C\)
in its support by the defining cone from
\(\OO_C^\vee\boxtimes\OO_C\) to the diagonal, with derived dual
understood. Away from the diagonal there is no cancellation of
this term. Thus the graph of the identity does not tell us the
entire support. Proposition~\ref{p:split} deliberately uses graph
containment at special points.

\paragraph{An untested factor.}
If all centers are products with an unrestricted extra K3 surface
\(S\), the blowup is the product of the smaller blowup with \(S\).
The exterior product of the identity kernel on the first factor
and the spherical twist kernel \(\mathcal I_{\Delta_S}[1]\) on
the second has positive-dimensional general support fibres. Thus
a hypothesis controlling all factors is needed for the claimed
minimality conclusion. This example does not affect the crepant
rigidity argument for disjoint vertical centers.

\paragraph{Which questions are settled.}
The support-dimension results concern all smooth projective complex
varieties. They do not imply the general existence of equivalences
for crepant maps. In the absolute reconstruction class, the latter
implication holds because the maps are isomorphisms. The uniqueness
of smooth projective partners there is also a restricted result:
in general even finiteness can fail, as in Lesieutre's rational
threefolds \cite{Les}. None of the statements require a derived
equivalence to be induced by an isomorphism on every object.

\end{document}